\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[a4paper,textwidth=151mm,textheight=229mm,centering,headheight=14pt,headsep=7mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{link}{RGB}{13,74,104}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Chebyshev bias for elliptic curves in short logarithmic intervals},pdfauthor={Chung Pang Mok and Huimin Zheng}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\good}{\substack{p\le x\\p\nmid N}}
\newcommand{\powers}{\substack{p^j\le x\\p\nmid N}}
\newcommand{\LL}{\Lambda(E,s)}
\newcommand{\bias}{\tfrac12-r}
\newcommand{\rms}[1]{\left\|#1\right\|_{T,h}}
\newcommand{\vphi}{\varphi}
\allowdisplaybreaks[1]
\title[Chebyshev bias for elliptic curves]{Chebyshev bias for elliptic curves in short logarithmic intervals}
\author[C. P. Mok]{Chung Pang Mok}
\author[H. Zheng]{Huimin Zheng}
\date{}
\begin{document}
\begin{abstract}
For an elliptic curve $E$ over $\mathbb Q$, we study the normalized prime sum $S_E(x)=(\log x)^{-1}\sum_{p\le x,\,p\nmid N_E}a_p(E)(\log p)/p$. We show that convergence of its triangular average to $1/2-r$ is equivalent to the Riemann hypothesis for $L(E,s)$ together with the equality of the analytic rank and the Mordell--Weil rank $r$. We obtain the same criterion from a local mean square bound. On every interval $[T,T+h]$ with $T\ge 2$ and $0<h\le 1$, the root mean square deviation of $S_E(e^t)$ from $1/2-r$ is $O_E(\log^2(2/h)/T)$ under these two hypotheses. The recent theorems of OpenAI supply both inputs. We also identify the term that separates these averages from pointwise convergence and deduce a quantitative estimate outside a set of finite logarithmic measure.
\end{abstract}
\maketitle

\section{The prime sum and two averages}

Let $E/\Q$ be an elliptic curve of conductor $N=N_E$. Write $r=\operatorname{rank}E(\Q)$ and $m=\ord_{s=1}L(E,s)$. We use the arithmetic normalization, so that
\[
 \LL=\left(\frac{\sqrt N}{2\pi}\right)^s\Gamma(s)L(E,s)
\]
is entire of order one and satisfies $\LL=\varepsilon_E\Lambda(E,2-s)$ by modularity \cite{BCDT}. We write $\mathrm{RH}_E$ for the assertion that every zero of $\LL$ has real part $1$.

At a prime of good reduction put $a_p=p+1-\#E(\Fp)$. The question in \cite[(3.4)--(3.5)]{MZ} asks whether, as $x\to\infty$,
\begin{equation}\label{sharp}
 S_E(x):=\frac{1}{\log x}\sum_{\good}\frac{a_p\log p}{p}
 \ \longrightarrow\ \bias .
\end{equation}
The normalization is that of a Mestre--Nagao sum. A rank-zero curve has predicted bias $1/2$, whereas a curve of positive rank has negative predicted bias. Kim and Murty \cite[Theorem 9 and Corollaries 10--11]{KM} showed that the existence of a finite limit forces $\mathrm{RH}_E$ and determines the limit as $1/2-m$. They also related existence to the original prime product conjecture of Birch and Swinnerton-Dyer \cite{BSD}.

We examine two ways of averaging the same sum. The first gives each prime a weight that decreases linearly to zero on the logarithmic scale. For $T>0$ put
\begin{equation}\label{mean}
 M_E(T)=\frac{2}{T^2}\int_0^T tS_E(e^t)\,dt
 =\frac{2}{T^2}\sum_{\substack{p\le e^T\\p\nmid N}}
 \frac{a_p\log p}{p}(T-\log p).
\end{equation}
For the second average, we measure the error on a moving interval, writing
\[
 \rms{f}=\left(\frac1h\int_T^{T+h}|f(t)|^2\,dt\right)^{1/2}.
\]
\begin{theorem}\label{main}
For a fixed elliptic curve $E/\Q$ the following statements are equivalent.
\begin{enumerate}
\item[\rm (i)] $\mathrm{RH}_E$ holds and $m=r$.
\item[\rm (ii)] $M_E(T)\to 1/2-r$ as $T\to\infty$.
\item[\rm (iii)] Uniformly for $T\ge2$ and $0<h\le1$,
\begin{equation}\label{local}
 \rms{S_E(e^t)-(\bias)}\ll_E \frac{\log^2(2/h)}{T}.
\end{equation}
\end{enumerate}
In \textup{(iii)} it suffices to take $h=1$. More generally, if $M_E(T)$ has any finite limit $c$, then $\mathrm{RH}_E$ holds and $m=1/2-c$.
\end{theorem}

OpenAI proves $m=r$ in \cite[Theorem 1.1]{OABSD} and $\mathrm{RH}_E$ in \cite[Theorem 1.1]{OARH}. Our proof separates these inputs from the implications between the criteria. In particular, the implication from (ii) to (i) uses neither assertion as a hypothesis. Estimate \eqref{local} gives convergence in mean square whenever $\log(1/h)=o(\sqrt T)$, for instance for $h=T^{-A}$ with any fixed $A>0$. It does not give \eqref{sharp} at every cutoff.

Triangular weights on prime powers enter the explicit formula of Mestre \cite{Mestre} and the rank bounds of Bober \cite[\S2A]{Bober}. The corresponding integrated formula appears in Suzuki \cite[\S3.1 and Theorem 4.1]{Suzuki} and in \cite[Corollary 1.4]{OARH} and \cite[Corollary 16.1]{OABSD}. For local mean squares, see Kaczorowski and Ramar\'e \cite{KR} on almost periodicity, Sheth \cite[\S3]{Sheth} on exceptional sets, and the closely related unit-interval tail estimate of twinheterodox \cite[Lemmas 3--4]{Twin}. We give the argument for the prime-only sum, keeping track of the interval length $h$. Section~\ref{sec:cut} relates the resulting estimates to the sharp cutoff.

\section{Removing prime powers}

At a good prime let $\alpha_p,\beta_p$ be the roots of $z^2-a_pz+p$ and set $A(p^j)=\alpha_p^j+\beta_p^j$ for $j\ge1$. At a bad prime set $A(p^j)=a_p^j$, where $a_p$ is $1,-1$ or $0$ for split multiplicative, nonsplit multiplicative or additive reduction, respectively. Put
\[
 B(t)=\sum_{p^j\le e^t}\frac{A(p^j)\log p}{p^j},\qquad
 H(T)=-\int_0^T B(t)\,dt .
\]
The bounded error below will give the factor $1/T$ in \eqref{local}.

\begin{lemma}\label{square}
For $t\ge 1$,
\begin{equation}\label{B}
 B(t)=tS_E(e^t)-t/2+O_E(1).
\end{equation}
\end{lemma}

\begin{proof}
The bad primes contribute $O_E(1)$. By Hasse's bound, the terms with $j\ge3$ contribute at most $2\sum_p(\log p)\sum_{j\ge3}p^{-j/2}<\infty$ in absolute value. Since $A(p^2)=a_p^2-2p$, it remains to show
\begin{equation}\label{mertens}
 \sum_{\substack{p\le y\\p\nmid N}}
 \left(\frac{a_p^2}{p}-1\right)\frac{\log p}{p}=O_E(1).
\end{equation}
Indeed, Mertens' estimate for $\sum_{p\le y}(\log p)/p$ with $y=e^{t/2}$ then gives the term $-t/2$.

Here is a short Fourier argument for \eqref{mertens}. Let $\mu$ put mass $(a_p^2/p-1)(\log p)/p$ at $\log p$ for every good prime. Hasse's bound and $\sum_{p\le y}\log p\ll y$ give $\sup_{v\in\R}|\mu|([v,v+1])<\infty$. For the unitary cuspidal representation $\pi$ attached to $E$, comparison of the Euler factors gives, for $\Re z>0$,
\[
 \int e^{-zu}\,d\mu(u)
 =-\frac{L'}{L}(1+z,\pi\times\widetilde\pi)
    +\frac{\zeta'}{\zeta}(1+z)+G(z).
\]
The higher powers give an absolutely convergent correction near $z=0$, and the finitely many bad factors are regular and nonzero there. Thus $G$ is holomorphic near zero. The simple Rankin--Selberg pole at $1$ \cite[\S2]{Hum} cancels the zeta pole in this difference of logarithmic derivatives. This applies also to CM curves.

Letting $z=\sigma+i\xi$ with $\sigma\downarrow0$ gives the Fourier transform of $\mu$ in tempered distributions, since the measure is supported in $[0,\infty)$ and has bounded variation on unit intervals uniformly in their position. Hence $\widehat\mu$ is smooth near zero. Choose a Schwartz function $\vphi$ of integral one whose Fourier transform is smooth and compactly supported in this neighborhood. Then $\mu*\vphi$ is Schwartz. For $V\ge0$,
\[
 \left|\mathbf1_{[0,V]}(u)-\int_0^V\vphi(v-u)\,dv\right|
 \ll_\vphi (1+|u|)^{-2}+(1+|u-V|)^{-2}.
\]
Integration against $|\mu|$ bounds the error uniformly. Thus $\mu([0,V])=\int_0^V(\mu*\vphi)(v)\,dv+O_E(1)=O_E(1)$, proving \eqref{mertens}.
\end{proof}

\section{Proof of the equivalence}

\subsection*{The converse}
Integrating \eqref{B} gives
\begin{equation}\label{link}
 H(T)=\frac{T^2}{2}\left(\frac12-M_E(T)\right)+O_E(T)
 \qquad(T\ge 1).
\end{equation}
Suppose $M_E(T)\to c$. For $\Re z>1/2$, absolute convergence of the logarithmic derivative justifies integration term by term and gives
\begin{equation}\label{lap}
 \frac{L'}{L}(E,1+z)=z^2\int_0^\infty H(T)e^{-zT}\,dT .
\end{equation}
Indeed the transform of $(T-u)_+=\max(T-u,0)$ for $u\ge0$ is $e^{-zu}/z^2$. Equation \eqref{link} gives $H(T)=O_E(1+T^2)$, so the integral in \eqref{lap} is holomorphic on $\Re z>0$. By meromorphic continuation $L(E,s)$ has no zeros in $\Re s>1$. The completion factor is regular and nonzero there. Reflection in the functional equation now gives $\mathrm{RH}_E$.

For real $\sigma>0$ we have
\[
 m=\lim_{\sigma\downarrow0}\sigma\frac{L'}{L}(E,1+\sigma)
   =\lim_{\sigma\downarrow0}\int_0^\infty
          \sigma^2 H(v/\sigma)e^{-v}\,dv=\tfrac12-c .
\]
The polynomial bound permits dominated convergence, and $\int_0^\infty v^2e^{-v}\,dv=2$. This proves the last assertion of Theorem~\ref{main} and the implication (ii) to (i).

\subsection*{The integrated explicit formula}
Assume $\mathrm{RH}_E$. Write $1+i\gamma$ for the zeros of the completed function, with multiplicity. For $t\ge0$ the integrated formula of \cite[proof of Lemma 11.13]{OARH} reads
\begin{equation}\label{explicit}
 H(t)=\frac{m}{2}t^2+c_Et+
 2\sum_{\gamma>0}\frac{1-\cos(\gamma t)}{\gamma^2}
 -\sum_{n\ge1}\frac{1-e^{-nt}}{n^2},
\end{equation}
where $c_E=\log(2\pi/\sqrt N)+\gamma_{\rm Euler}$.
To see the normalization, pair opposite ordinates in the Hadamard product for $\Lambda(E,1+z)$. Its logarithmic derivative is odd by the functional equation, and is therefore
\[
 \frac{m}{z}+\sum_{\gamma>0}\frac{2z}{z^2+\gamma^2}.
\]
Subtract the logarithmic derivative of the completion factor, using
$\Gamma'(1+z)/\Gamma(1+z)=-\gamma_{\rm Euler}+\sum_{n\ge1}(1/n-1/(n+z))$.
Dividing by $z^2$ in \eqref{lap} gives \eqref{explicit} by uniqueness of Laplace transforms. Both series in \eqref{explicit} converge absolutely and uniformly because $\sum_{\gamma>0}\gamma^{-2}<\infty$. In particular \eqref{link} yields $M_E(T)=1/2-m+O_E(T^{-1})$.

\subsection*{Mean square on a moving interval}
To differentiate the zero sum in \eqref{explicit} we use the local zero count
\begin{equation}\label{count}
 \#\{\gamma\in [u,u+1]\}\ll_E \log(2+u)\qquad(u\ge0),
\end{equation}
which follows from the zero-counting formula \cite[Theorem 3.1]{Sheth}. The next estimate is also a consequence of the unit-interval tail bound in \cite[Lemma 3]{Twin}, by truncating at height $2/h$.

\begin{lemma}\label{zeros}
The series $U(t)=2\sum_{\gamma>0}\sin(\gamma t)/\gamma$ converges in $L^2$ on every bounded interval. For $0<h\le1$ one has
$\rms{U}\ll_E\log^2(2/h)$ uniformly in $T\in\R$.
\end{lemma}
\begin{proof}
By \eqref{count} the sum of $1/\gamma$ for $0<\gamma<1/h$ is $O_E(\log^2(2/h))$. For a finite selection of ordinates $\gamma\ge1/h$ group the terms according to $k\le h\gamma<k+1$. The sum of their absolute coefficients in group $k$ is bounded by
\[
 b_k=\sum_{k\le h\gamma<k+1}\frac1\gamma
 \ll_E \frac{\log(2+(k+1)/h)}{k},\qquad k\ge1.
\]
Choose a nonnegative smooth function $w$ of compact support with $w\ge1$ on $[0,1]$. For the chosen ordinates the square of the norm of $\sum_\gamma e^{i\gamma t}/\gamma$ is bounded by
\[
 \frac1h\int_\R w\left(\frac{t-T}{h}\right)
       \left|\sum_\gamma\frac{e^{i\gamma t}}{\gamma}\right|^2\,dt
 \ll \sum_{k,l\ge1}\frac{b_k b_l}{(1+|k-l|)^2}
 \ll \sum_{k\ge1} b_k^2 \ll_E \log^2(2/h).
\]
In the first inequality expand the square and use the rapid decay of $\widehat w(h(\gamma-\gamma'))$. The second follows from $2b_kb_l\le b_k^2+b_l^2$. For tails one may restrict the last sum to the groups meeting the tail, so the finite sums are Cauchy for each fixed $h$. Taking imaginary parts proves the claim.
\end{proof}

Differentiating \eqref{explicit} in distributions is now justified by Lemma~\ref{zeros}. Since $H'=-B$ almost everywhere and $\sum_{n\ge1} e^{-nt}/n$ is bounded for $t\ge2$, Lemma~\ref{square} gives
\[
 t\big(S_E(e^t)-(1/2-m)\big)=-U(t)+O_E(1)
 \quad\text{for almost every }t\ge2.
\]
Taking norms and using $t\ge T$ proves (iii) under (i). Finally, assuming (iii) just for $h=1$, Cauchy--Schwarz gives
\[
 \int_n^{n+1}t\,|S_E(e^t)-(\bias)|\,dt\ll_E 1
 \quad(n\ge2).
\]
Summing over the unit intervals meeting $[2,T]$ and using \eqref{mean} proves (ii) with error $O_E(1/T)$. This finishes the proof of Theorem~\ref{main}.

\section{The sharp cutoff}\label{sec:cut}

Define $\Psi_E(x)=\sum_{\powers} A(p^j)\log p$, with $j\ge1$. The following formula makes explicit what is lost on passing to the triangular average. Compare \cite[(4.12)]{KM}, where the error before normalization is $o(\log x)$.

\begin{proposition}\label{error}
Under $\mathrm{RH}_E$, for all $x\ge 2$,
\begin{equation}\label{res}
 S_E(x)=\frac12-m+\frac{\Psi_E(x)}{x\log x}
             +O_E\left(\frac1{\log x}\right).
\end{equation}
\end{proposition}
\begin{proof}
Put $T=\log x$. Apply $f(T)\mapsto f(T)-\int_0^T e^{v-T}f(v)\,dv$ to $H$. A term $(T-u)_+$ with $0\le u\le T$ contributes $1-e^{u-T}$. Consequently
\[
 H(T)-\int_0^T e^{v-T}H(v)\,dv
 =-B(T)+\frac1x\sum_{p^j\le x}A(p^j)\log p .
\]
This identity includes the endpoint $p^j=x$, where the two terms on the right cancel. The left side is $mT+O_E(1)$ by \eqref{explicit}, since the operator sends $T^2/2$ to $T-1+e^{-T}$ and preserves boundedness. Omitting bad primes in the final sum costs $O_E((\log x)/x)$ after division by $x$. Now use \eqref{B} and divide by $T$.
\end{proof}

\begin{corollary}\label{excep}
Assume $\mathrm{RH}_E$ and $m=r$. There is a measurable set $\mathcal B_E\subset[2,\infty)$ of finite logarithmic measure such that, as $x\to\infty$ outside $\mathcal B_E$,
\[
 S_E(x)=\bias+O_E\left(\frac{(\log\log x)^2}{\log x}\right).
\]
For convergence in \eqref{sharp} at all cutoffs, each of the following conditions is necessary and sufficient.
\begin{align*}
 &\Psi_E(x)=o(x\log x),\\
 &\sum_{\good}a_p=o(x),\\
 &\prod_{\good}\frac{\#E(\Fp)}p\sim C_E(\log x)^r
 \quad\text{for some }C_E>0 .
\end{align*}
\end{corollary}
\begin{proof}
By Sheth \cite[Theorem 3.4]{Sheth}, $\Psi_E(x)\ll_E x(\log\log x)^2$ outside a set with $\int_{\mathcal B_E}dx/x<\infty$. Substitute in \eqref{res}, which also gives the first criterion. By Hasse's bound the prime squares contribute $O(x)$ to $\Psi_E(x)$, and all higher powers contribute $O(x^{5/6}\log x)$, using $\sum_{p\le y}\log p\ll y$. Thus partial summation in both directions gives the second criterion. The equivalence with the last condition follows from Conrad \cite[Theorem 1.3]{Conrad} and Kuo and Murty \cite[Theorems 2 and 3]{Kuo}.
\end{proof}

The exceptional-set assertion alone does not estimate the contribution of $D=\{t\ge\log 2:e^t\in\mathcal B_E\}$ to \eqref{mean}. To recover (ii) by integration one needs $\int_{D\cap[0,T]}t S_E(e^t)\,dt=o(T^2)$. The unit-interval estimate controls this contribution, whereas finiteness of $|D|$ by itself gives no size bound on the integrand.

\subsection*{Use of artificial intelligence}
OpenAI Codex helped locate and compare references, develop and check the arguments, and prepare the English text and \LaTeX{} source from a Chinese research note. The manuscript was written primarily with AI. The submitting author confirms that the full mathematical content has been checked and understood by a human. The proofs in this note have not been formally verified.

\end{document}